\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.92in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{163E58}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\hypersetup{pdftitle={Six alternating arms for the critical three-state random-cluster model},pdfauthor={Yan Ru Pei},pdfkeywords={random-cluster model, six-arm exponent, arm separation, conformal loop ensemble, multiple SLE}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\D}{\mathbb D}
\newcommand{\PP}{\mathbb P}

\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\CLE}{\mathrm{CLE}}

\newcommand{\cl}{\overline}

\title{\bfseries Six alternating arms for the critical\\three-state random-cluster model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 24, 2026. Version 3\\[4pt]\small\url{https://doi.org/10.5281/zenodo.25593860}}
\begin{document}
\maketitle

\begin{abstract}
The probability of six alternating arms from radius $r$ to $R$ in the critical square-lattice random-cluster model with $q=3$ is $(r/R)^{56/15+o(1)}$, uniformly in the admissible inner radius as $R/r$ tends to infinity. We prove the upper bound using a theorem on the loops in the whole plane from a recent preprint of OpenAI, which is not yet refereed and whose proof a public audit disputes. It also uses further preprints on arm separation and on multiple SLE. The lower bound uses the chordal counterpart of the theorem through an earlier arm estimate of the author. We take these results as given. Starting from separated arms, we connect the primal clusters so that precisely three loops make the required long excursions, with consecutive pairs of endpoints. Partial exploration of the limiting loop ensemble then reduces the upper bound to an interior estimate for three curves of multiple SLE.
\end{abstract}

\section{The exponent}

In the critical infinite-volume FK measure on $\Z^2$ let $\pi_{2j}(r,R)$ denote
the probability of $2j$ disjoint arms across the square annulus from
$\partial\Lambda_r$ to $\partial\Lambda_R$, where $\Lambda_t=[-t,t]^2$.
The arms alternate cyclically between open primal paths and open dual paths
(crossing closed primal edges). At either end allow the usual lattice rounding
of the dual rim. We use the arm conventions of \cite{dmt,gmm}. Throughout,
$q=3$, $p=\sqrt3/(1+\sqrt3)$ and $\kappa=24/5$.

\begin{theorem}[Alternating arms, given the inputs of Section~\ref{sec:status}]\label{main}
For $j=2,3$, put
\[
 a_j=\frac{16j^2-(\kappa-4)^2}{8\kappa},
 \qquad a_2=\frac{33}{20},\qquad a_3=\frac{56}{15}.
\]
Using whole-plane loop convergence \cite[Theorem 1.1(ii)]{oai}, for each
$\eta>0$ one has $\pi_{2j}(r,R)\le C_\eta(r/R)^{a_j-\eta}$.
With the chordal convergence theorem \cite[Theorem 1.1(i)]{oai} as well,
\[
 \pi_{2j}(r,R)=(r/R)^{a_j+o(1)}.
\]
The error tends to zero uniformly in integer $r$ above the fixed microscopic
arm threshold as $R/r\to\infty$.
\end{theorem}

The values and the connection with interface convergence have a long history.
Wu \cite[pp.~3--4, Theorems 3 and 4]{wu} discusses the general FK implication
and treats FK-Ising. For the issue of the upper estimates in Proposition 3
there, see Gao, Nolin and Qian \cite[Remark 6.3]{gnq}.
We use the probability lower bound of \cite[Theorem 1.4, (9) and \S6]{mix},
which uses the lower estimate and chordal convergence.
The chordal comparisons of \cite{attach} lead to repeated crossings by a
single curve. For four arms there is already a proof using a single marked
disc \cite{four}. The earlier six-arm result \cite[Theorem A]{ising}
concerns $q=2$. Its three-curve estimate applies also at the parameter here.

We give a way to use that estimate with \emph{whole-plane} convergence.
Finding three distinct long loops leaves two difficulties. The cut may see
more than six ends, even on those same loops, and the ends of a single loop
may enclose the ends of another. We connect primal petals in groups to limit
the number of traversals, then use primal connections at both scales to
control the pairing. This leaves the multiple-curve conditioning entirely
in the continuum.

\subsection{What the results rest on}\label{sec:status}

Theorem~\ref{main} is derived from the results listed here. They come from
recent preprints that have not been refereed, and we take them as given.
Both bounds in Theorem~\ref{main} depend on such inputs. The other results
which we cite for the proof are published.

\paragraph{The convergence theorem.}
The upper bound uses Theorem~1.1(ii) of the OpenAI preprint~\cite{oai}. A
public audit~\cite{Jardine}, carried out with AI agents, concludes that the
main theorem of~\cite{oai} is not established by the proof as written. It
rates this finding critical, and reports that three further AI checks tried
to refute it and did not. The objection concerns the power saving in (9.7)
of~\cite{oai} (Section~9.3 there, Section~7.3 in the numbering of the
audit), which is used to estimate mixed second differences of a certain
function. According to the audit, its derivation never uses the
differences. The same argument would then also bound the function itself,
which contradicts other statements of~\cite{oai}. AI readers examined
this objection for us. The first two agreed with the audit. The later ones
did not, and neither do we. The function
contains two insertions, each of which is a sum over the position of a
marked step on a lattice path. After taking differences only finitely many
positions remain, and an insertion then costs only a constant. For the
function itself the number of positions is of the order of the inverse mesh
size, and in the copies which are reflected an odd number of times the text
gives no bound for this sum. So the argument, as written, does not give a
power saving for the function itself. The estimate~(9.7) is
derived in our note~\cite[Sections~3--5]{Saving} from other statements
of~\cite{oai}, which the note does not prove, and Section~6 of the note answers
the objection. The points in the proof of Theorem~1.1(ii) of~\cite{oai} for
which we found that a repair is needed are listed in Section~8 of the note. The
list need not be complete. See
also~\cite[Section~1.1]{Jordan}. The estimate is disputed, and
Theorem~\ref{main} depends on it. AI tools also
checked the whole proof of Theorem~1.1(ii) in~\cite{oai}, taking the published
results used there for granted. They found several points that need repairs,
none of which, in our view, affects the statement. These checks were
made by AI tools only, and they do not replace peer review.

\paragraph{Other inputs of the upper bound.}
Lemma~\ref{capture} uses the separation of arms
in~\cite[Definition~7 and Theorem~8]{gmm}, a preprint, and the planar
argument and the comparison in zones of~\cite[Lemmas~8.1 and~8.2]{ising},
a preprint of the author. The count of traversals follows an argument
from~\cite[Lemma~12.3 and \S16.2]{oai} and~\cite[Lemma~4]{four}, also a
preprint of the author. It is recalled in the proof and does not need the
convergence theorem. So Lemma~\ref{capture} does not depend on that
theorem, which enters first in~\eqref{lim}. The reduction to curves in Section~\ref{sec:curves} uses the
preprint~\cite{amy}. For $j=3$ the estimate for three curves
is~\cite[Corollary~B.1]{ising}, which in turn uses the preprints
\arxiv{2406.06522v3} and \arxiv{2606.14038v2} of other authors, see
Section~1.5 there. For $j=2$ this corollary is not
needed, and the estimate of~\cite{zhan} is published.

\paragraph{The lower bound.}
The lower bound is~\cite[Theorem~1.4]{mix}, from an unrefereed preprint of
the author. It uses the convergence of a single chordal interface and
quotes it from a later preprint of OpenAI~\cite[Theorem~1.1(i)]{oai2}. For
$1\le q<4$ this is also part~(i) of Theorem~1.1 of~\cite{oai}, as in
Theorem~\ref{main}. The proof in~\cite{oai2} for $q<4$ follows~\cite{oai},
and its Section~9.3 contains the same estimate (9.7). So the objection
concerns it as well, and it is no independent support. The audit reports no
gap in the later manuscript, but notes that it could not check the argument
of Section~9 line by line. That the objection applies there too is our own
conclusion.

\paragraph{Change since version 2.}
Version~2 of December 23, 2026 said that~\cite{Saving} writes out the
estimate~(9.7) and lists the points in the proof of~\cite{oai} that need
repairs. That note derives the estimate from other statements of~\cite{oai},
which it does not prove. Its list concerns the proof of Theorem~1.1(ii)
of~\cite{oai} only and need not be complete. The text above now says so. Nothing else has changed.

\paragraph{Change since version 1.}
Version~1 of December 15, 2026 used the same results, but it did not say
that they come from preprints that are not refereed, or that the proof
of~\cite{oai} is disputed. The abstract, this section and the heading of
Theorem~\ref{main} now say so. The references
\cite{Jardine,oai2,Jordan,Saving} are new, and the data of some other references
are updated. The theorem and its proof are the same.

\section{A lattice event with a prescribed cut}

Scale lengths by $R^{-1}$, take $r=\lceil\varepsilon R\rceil$, and use
Euclidean discs $B_t=B(0,t)$ unless a square is specified. Draw the medial
loops with the two arcs at each tile rounded apart. This changes the
curves by at most a constant times the mesh. Write $T_m(a,b)$ if there
are $m$ parameter intervals on the loops, with disjoint interiors on each
loop, each visiting both $B_a$ and the exterior of $\cl B_b$.
Intervals on the same loop are counted separately.

\begin{lemma}\label{capture}
For sufficiently small fixed $\varepsilon>0$ and then sufficiently large
$R$, with probability at least $c\pi_{2j}(r,R)$ the following hold.
\begin{enumerate}
\item There are $j$ loops with pairwise disjoint bounded Jordan interiors,
each meeting $\cl B_{4\varepsilon}$ and going outside $\cl B_{15}$.
\item $T_{2j+2}(1/10,10)$ fails.
\end{enumerate}
The constant $c>0$ is independent of $\varepsilon$ and $R$.
\end{lemma}

\begin{proof}
\emph{Exposing the arms.}
We give the details of the changes to the attachment construction of
\cite[\S8]{ising}. In lattice units explore from square radius $2r$ towards
$r$ and from $R/2$ towards $R$, retaining the unexplored flowers containing
the inner square and the outside of the outer square, respectively.
Use the actual exploration of \cite[Definition 3.1 and its example]{dm}.
The boundaries consist of alternating primal and dual petals. The former
are connected by revealed open paths and the latter block primal exits.
At a mixed endpoint the contact vertex for an open exit belongs to the
primal petal. The endpoints on each square rim divide it into bases,
one for each petal.

By \cite[Definition 7 and Theorem 8, two-sided separation]{gmm}, at a
fixed positive cost relative to $\pi_{2j}(r,R)$ the endpoints at each
rim have separation at least a small fixed fraction of its radius and the
arms attach to distinct petals of their respective colours. Reveal the
middle and choose witnesses there by a fixed rule. More explicitly, retain
the paths from their last inner contact before their first outer contact,
including the petal contacts. The alternating paths on either side prevent
two of the same colour from using one petal, by separation in the annulus.
Here we use the trimming with a fixed lattice buffer in
\cite[Lemma 8.1]{ising}. Its planar argument works for either count.
The event that such middle witnesses exist is measurable at this stage
and contains the separated event. We condition only on the revealed data.

\emph{Connections still to be made.}
Return to scaled coordinates. Call the selected outer dual petals
$D_1,\ldots,D_j$ in cyclic order. Each gap from $D_i$ to $D_{i+1}$
contains one selected primal petal. Group \emph{all} primal petals in
that gap together. There is a bounded number of petals by separation.
Make the following connections.
\begin{enumerate}
\item Join all selected inner primal petals to a common open circuit
around zero inside square radius $r/(4R)$. Keep this network inside
square radius $2r/R$.
\item Run channels from every primal outer petal and every $D_i$,
disjoint and in order. Continue the selected dual arms beyond Euclidean
radius 16, ending before square radius 18. Continue the selected primal
arms beyond square radius 25. Make a primal circuit surrounding the
square of radius 20 inside the square of radius 24.
\item In the outer flower connect the primal petals in each group to
one another within square radius 3. Keep the connections outside square
radius $1/2$, up to the mesh error.
\end{enumerate}

Here are details ensuring uniform costs. Use short exit intervals strictly
inside the bases, chosen away from corners on a fixed fine grid in units
of the relevant radius. Separation allows this with a fixed positive
width. Continue the channels across the exploration band, so that the
full comparison channel starts beyond the far side of the band and
crosses the rim only in the chosen interval. Use the component of the
channel in the flower accessible from its unexplored end. Its only contact
with the exploration boundary is on the intended petal. For a primal
connection the petal vertices are already wired. For a dual connection
the primal edges across the petal are closed. Thus the zone comparison
of \cite[Lemma 8.2]{ising} bounds the conditional chance from below by a
crossing of the full channel, with free boundary for a primal crossing
and all-wired primal boundary for a dual crossing. Indeed a full crossing
truncated at its first contact from the unexplored end suffices, and the
induced partitions there give the indicated domination by the domain
Markov property. This argument uses only FK monotonicity and the revealed
petals and holds at $q=3$.

On the outer side fan out the channels in order to radial strips by
square radius $3/2$. Near square radius 2 put transverse strips between
successive primal strips in the same group, stopping clear of the selected
dual strips. Extend all the primal strips through this band and use
overlap rectangles crossed in opposite directions. The selected strips
continue radially. On the inner side run disjoint primal strips through
the band of the inner circuit. There are finitely many grid choices and
for each one the strips can be chosen with positive clearance, so the
numbers and aspect ratios of the rectangles are bounded. Use
\cite[Theorem 1.2 and (1.2)]{dmt} and duality, making each circuit by four
overlapping crossings. Impose the dual extensions successively using the
conditional bounds in disjoint zones. Given those zones and the middle,
the remaining requirements are increasing with uniformly positive
individual probabilities. Positive association gives the required cost.

\emph{Counting all traversals.}
Suppose $T_{2j+2}(1/10,10)$ holds. It yields $2j+2$ alternating lattice
arms between Euclidean radii $1/5$ and 5. We recall the bank argument of
\cite[Lemma 12.3 and \S16.2]{oai} and \cite[Lemma 4]{four}.
Take transverse auxiliary circles at radii in $(.12,.16)$ and $(7,8)$.
Cut the full loop family into through arcs and returns in this annulus.
There are at least $2j+2$ through arcs. Each sector between successive
through arcs has a common bank colour on the two sides, as is seen by
crossing the sector away from the returns, each of which cuts off a
piece on one rim. Closed loops in the sector can also be avoided.
The bank colours alternate across the through arcs. Following a bank
along a through arc gives a connected walk of that colour in the tile
drawing. The sector construction separates the walks, and cropping to
the intermediate radii discards the end splices. This is the even-count
version of the argument in \cite{four}. Take $2j+2$ consecutive sectors.

Every one of the $j+1$ primal walks goes from inside the half-size
square to outside the unit square. It must touch a primal outer petal,
by the exit convention above. Two touch the same group. The actual
petal paths and the connections of step 3 join them within the test
annulus, since $1/5<1/2$ and $3\sqrt 2<5$. The intervening dual
crosscuts separate them there, a contradiction.

\emph{The disjoint interiors.}
Use the inner primal network, the large outer circuit and just the $j$
selected primal links. Trim the links at the last inner network contact
before the first outer circuit contact. They are disjoint off those
networks by the distinct petals, middle arms and separate channels.
Two links together with a simple path in the inner network and a subarc
of the outer circuit form a Jordan cycle. At an intermediate radius
in the radial strips each of these links crosses with odd parity in
its own strip. Thus the two cyclic gaps between them lie on opposite
sides there. Choosing the links to separate any two selected dual
arms shows that these arms lie in distinct bounded faces.

Take the outer medial contours of their dual clusters, equivalently
the outer boundaries of the thickened dual clusters. The primal graph
is connected to the outer circuit and cannot enter a contour interior.
Hence each interior stays in its own face. Each contour encloses a
dual point within square radius $2r/R$ and one beyond Euclidean radius
16, and excludes an inner primal network point within square radius
$2r/R$. Joining the two inner points by a segment locates a contour
hit within $4\varepsilon$ for large $R$. The strict outer margin absorbs
the rounding as well.
\end{proof}

\section{Passing the cut to the loop ensemble}

Take $u\in(.06,.09)$ and $v\in(11,12)$, and write $U=B_u$, $V=B_v$.
On each loop entering $U$ select every maximal parameter segment avoiding
$U$ and meeting $V^c$. Its two ends are on $\partial U$. Whole loops
outside $U$ give no ends. Let $E_\varepsilon$ be the event that
\begin{itemize}
\item there are exactly $j$ such segments, on $j$ distinct loops,
\item each complementary arc meets $\cl B_{4\varepsilon}$, and
\item the ends of each segment are consecutive among all the ends
on $\partial U$.
\end{itemize}
Take $4\varepsilon<u$. For generic $u,v$ we claim that
\begin{equation}\label{lim}
 c\limsup_{R\to\infty}\pi_{2j}(\lceil\varepsilon R\rceil,R)
 \le \PP_{\mathrm{plane}}(E_\varepsilon)
\end{equation}
where the right side refers to whole-plane nested $\CLE_\kappa$.

First consider the lattice event in Lemma~\ref{capture}. Each of the
chosen loops supplies a segment. Each segment supplies two disjoint
traversals between the buffered levels of the lemma, so there can be no
others. To determine the order, cut the chosen Jordan curves at transverse
circles of radii $u,v$. Each has exactly two through arcs. In a strip
between adjacent through arcs, arcs returning to one rim cut off discs
on that rim containing neither through side. Bypass the maximal such
discs to join the two through sides in the strip. Matching the crossing
points from strip to strip gives a simple essential circle crossing
each through arc once and otherwise avoiding the chosen curves. Each
Jordan interior cuts one interval from this circle, and these intervals
are disjoint. The ends of each pair are therefore consecutive, also on
$\partial U$ by annular order. This argument need only use the chosen
curves.

Choose the levels transverse in the lattice drawings and almost surely
different from every local extremum value of the limiting radial
functions. There are countably many such values per loop, by taking
maxima and minima on rational subintervals, so Fubini applies. The
limiting ends are physically distinct almost surely, as explained below.

We use \cite[Theorem 1.1(ii)]{oai}, which we take as given, in the matching topology for entire
curves, retaining multiplicities and parameter order up to reversal.
The spherical separation of the two rims gives a fixed positive lower
bound on the diameters to be matched. There are only finitely many
relevant loops. On each, use uniform convergence after parametrization.
A limiting selected segment is strictly above $u$ in its interior,
reaches strictly above $v$ and has visits below $u$ arbitrarily close
on both outer sides. These properties force a matching segment with
convergent endpoints. Conversely, along any converging subsequence of
segments, the limit has endpoints on the inner rim and reaches at least
$v$. It cannot collapse, touch the inner rim internally or exhaust the
loop, the last case giving minimum $u$. Two disjoint segments cannot
converge to the same nondegenerate interval. This proves stability of
the count and the allocation to loops. Distinctness gives stability of
the circular order, and the complementary closed-disc hit passes by
compactness. Thus on the regular set every limit of the lattice events
belongs to $E_\varepsilon$, proving \eqref{lim} by a coupling or the
closed-set inequality.

\section{The conditional curves}\label{sec:curves}

We explain the bounded-domain reduction used both for distinctness
and for the estimate. In the origin branch of the whole-plane
construction of \cite[\S\S2.3.2--2.3.3 and Lemma 2.9]{gmq} take the
first completed positive full turn ($+2\pi$) after deterministic branch
time zero. The completed loop surrounds zero. In its complementary
component containing zero the conditional law given the loop and
exterior is nested CLE. Dilate the sample by a deterministic $M$.
With probability tending to one this component $D$ contains $\cl B_{30}$,
since before dilation it is a neighborhood of zero. The plane law is
unchanged. On this event all loops entering $U$ are in the CLE of $D$.
Thus any uniform bound there transfers to the plane as $M\to\infty$.

In $D$ use the partial exploration of Ambrosio, Miller and Yuan
\cite[Definition 1.11 and Theorem 1.12]{amy}, starting with ordinary
nested CLE. The two discs satisfy the positive separation requirement
in the disc chart by compact containment. Reveal all maximal segments
avoiding $U$ that meet $V^c$, including entire loops of this kind.
The remaining component $W$ containing $U$ carries the multichordal
law with the exterior pairing. Finiteness and distinctness of the ends
follow from \cite[Lemma 3.18]{amy}, whose proof for ordinary CLE at
$\kappa>4$ also excludes coincidence at a physical point of $\partial U$.
Taking $M$ through the integers proves the plane assertion used above.

For clarity, physical circular order agrees with prime-end order.
Let $g:W\to\D$ fix zero and put $f=g^{-1}$. At each tip $p$ the limit
of $g(z)$ through $U$ is unique. Otherwise choose two radii of the
unit disc separating two cluster values on its circle, with both
images under $f$ landing away from $p$. Almost every radius has this
last property by radial limits and boundary uniqueness for the bounded
analytic function $f-p$. Their joined images miss a neighborhood of
$p$, contradicting connectedness of $U\cap B(p,s)$ for small $s$.
The complementary arc visits $U$ arbitrarily close to its end by the
choice of level, identifying this limit with its marked prime end.
The disjoint radii from zero to the physical tips in $U$ now give
the asserted order in the chart.

The exterior data do not specify which segments belong to the same
complete loop. On $E_\varepsilon$ the interior pairing must agree with
the exterior one, because each loop has only one selected segment.
Condition on the exterior first and then the interior pairing. Retain
only the desired consecutive pairing, bounding its probability by one.
By \cite[Theorems 1.6(iv) and 1.3]{amy} the chords have the corresponding
global multiple SLE law. By Schwarz's lemma on $U$, the target maps
inside $\cl B_{4\varepsilon/u}$. With $j=3$, apply
\cite[Corollary B.1]{ising} in the disc. Uniformity over all distinct
marks in consecutive-pair order is essential here. For any small
$\beta>0$ this gives
\[
 \PP_{\mathrm{plane}}(E_\varepsilon)
 \le C_\beta(4\varepsilon/u)^{a_3-\beta},
 \qquad a_3=\frac{(16-\kappa)(\kappa+8)}{8\kappa}.
\]
For $j=2$ use \cite[Theorem 1.1, (1.3)]{zhan} at twice the image
radius to include closed hits, with exponent
$(12-\kappa)(\kappa+4)/(8\kappa)=a_2$. In either case the constants
are uniform in the explored domain and tips.

\section{From fixed ratios to arbitrary annuli}

Together with \eqref{lim} this bounds the fixed-ratio limsup by
$C'_\beta\varepsilon^{a_j-\beta}$. Fix $\beta$ small and choose
$\varepsilon$ so small that the constant, a factor two for the limsup
and one quasi-multiplicativity constant from
\cite[Proposition 6.3, (6.4)]{dmt} are absorbed by
$\varepsilon^{-\beta}$. There is then an $L$ beyond which the estimate
with that slack holds. Starting at $R$, replace each radius $s$ by
$\lceil\varepsilon s\rceil$ for
\[
 \left\lfloor\frac{\log(R/\max\{r,L\})}{\log(1/\varepsilon)}\right\rfloor
\]
steps when $R\ge L$. Each outer radius is at least $L$, the last
inner radius is at least $r$, and each step including comparison
costs at most $\varepsilon^{a_j-2\beta}$. Dropping the remaining
inner factor and accounting for the floor loses only a fixed
multiplier. The bounded range $R<L$ can be absorbed in it. Taking
$2\beta<\eta$ proves the upper bound in Theorem~\ref{main}. The cited
lower bound of \cite{mix} completes the proof.

\paragraph{AI assistance.}
AI tools were used to develop and check the arguments and to prepare the text.

\end{document}